\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype,amsmath,amssymb,amsthm}
\usepackage[letterpaper,hmargin=1.13in,vmargin=1.03in]{geometry}
\usepackage[unicode,colorlinks=true,allcolors=black]{hyperref}
\hypersetup{pdftitle={Strict monotonicity and local slope bounds for the Blume–Capel critical curve},
 pdfauthor={Yan Ru Pei},pdfkeywords={Blume-Capel model, critical curve, dilute random-cluster model, stochastic domination}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newcommand{\Z}{\mathbb Z}
\newcommand{\R}{\mathbb R}
\newcommand{\E}{\mathbb E}
\newcommand{\Cov}{\operatorname{Cov}}
\newcommand{\ind}{\mathbf{1}}
\newcommand{\bc}{\beta_{\mathrm c}}
\newcommand{\pc}{p_{\mathrm c}}

\newcommand{\ord}{\preceq}
\title{Strict monotonicity and local slope bounds\\for the Blume--Capel critical curve}
\author{Yan Ru Pei\\{\small Independent researcher, USA}}
\date{November 19, 2026}
\begin{document}
\maketitle
\begin{abstract}
For the nearest-neighbour Blume--Capel model on \(\Z^d\), \(d\ge2\), we prove
that the critical inverse temperature is strictly decreasing in the reduced
crystal field that favours occupied sites. This answers a question of
Gunaratnam, Krachun and Panagiotis. On every compact field interval the
drop in critical inverse temperature is bounded above and below by positive
constants times the field increment. The lower bound comes from updating
one site together with its incident bonds in the dilute random-cluster
representation. For the upper bound, two adjacent sites retain a common
bond even when every exterior neighbour is vacant.
Both comparisons hold across continuous and discontinuous transitions.
\end{abstract}

\section{The critical curve}

Each site of the Blume--Capel model carries a spin \(s_x\in\{-1,0,1\}\).
The state \(0\) is a vacancy. We use the zero-magnetic-field Gibbs weight
with exponent
\[
  \beta\sum_{\langle x,y\rangle}s_xs_y+\Delta\sum_x s_x^2 ,
\]
where the first sum counts unordered nearest-neighbour pairs once. Thus
\(\Delta\) is a reduced crystal field: increasing it rewards either sign of
an occupied spin. Write \(\langle\cdot\rangle^+_{\beta,\Delta}\) for the
infinite-volume plus state and set
\[
   \bc(\Delta)=\inf\{\beta\ge0:\langle s_0\rangle^+_{\beta,\Delta}>0\}.
\]
Gunaratnam, Krachun and Panagiotis proved that this curve is continuous
and nonincreasing. They asked whether it can have a flat interval
\cite[Theorem~1.1 and Remark~3.9]{gkp}. A flat interval would mean that
making vacancies more costly over that entire range leaves the onset of
magnetic order at the same temperature.

\begin{theorem}\label{thm:main}
Let \(d\ge2\). For every compact interval \(I\subset\R\) there are
\(0<c_I\le C_I<\infty\) such that, for \(\Delta_1<\Delta_2\) in \(I\),
\begin{equation}\label{eq:slopes}
 c_I(\Delta_2-\Delta_1)
 \le \bc(\Delta_1)-\bc(\Delta_2)
 \le C_I(\Delta_2-\Delta_1).
\end{equation}
In particular, \(\bc\) is strictly decreasing, and both \(\bc\) and its
inverse on its image are locally Lipschitz.
\end{theorem}

In the dilute random-cluster coordinates \(a=e^\Delta/(1+e^\Delta)\)
and \(p=1-e^{-2\beta}\), the critical curve is
\(\pc(a)=1-e^{-2\bc(\Delta)}\) \cite[Proposition~3.4]{gkp}. These changes
of variables have strictly positive derivatives in their interiors.
Thus the same local two-sided bounds hold for the drop of \(\pc(a)\)
on \(0<a<1\). Equation~\eqref{eq:slopes} also implies
\(-C_I\le\bc'(\Delta)\le-c_I\) almost everywhere in the interior of \(I\).

The proof compares two systems in which the field and inverse temperature
move in opposite directions. One site suffices to see the effect of the
field: every increasing event on its bonds and occupation either requires
the site to be occupied or is certain. A single site surrounded by vacancies,
however, feels no interaction at any temperature. A pair of adjacent sites
has an internal bond even in that exterior. We use the pair update of
\cite[Proposition~3.7]{gkp} and quantify its temperature response. The two
comparisons together yield~\eqref{eq:slopes}.

\section{Local updates in the dilute random-cluster model}

In the dilute random-cluster representation of Graham and Grimmett
\cite{gg}, write \(\psi_x=s_x^2\) for occupation and let \(\omega_e\)
indicate that bond \(e\) is open. Given the spins, a bond between equal nonzero spins opens
independently with probability \(p=1-e^{-2\beta}\). All other bonds close.
The joint variables \((\psi,\omega)\) are ordered coordinatewise. We write
\(\mu\ord\nu\) when every increasing event has probability at least as
large under \(\nu\) as under \(\mu\).

A block \(B\) consists of its sites \emph{and all bonds incident to them},
including bonds that leave \(B\). Freeze the remaining sites and bonds.
For the conditional law inside, the exterior supplies the occupied
neighbours outside \(B\) and the partition of those neighbours into exterior
open clusters, including any boundary wiring. Contract each partition
class to a vertex. Given the occupations in \(B\), an incident bond
is eligible when both endpoints are occupied. On the resulting multigraph
let \(m\) be the number of eligible bonds, \(F\) the subset of open bonds,
and \(k\) the number of components, including isolated occupied vertices
and contracted exterior vertices. Up to a factor common to all block
configurations, their weights are
\begin{equation}\label{eq:weights}
 e^{\Delta\sum_{x\in B}\psi_x}\,e^{-m\beta}
 (e^{2\beta}-1)^{|F|}\,2^{k}.
\end{equation}
Indeed, an eligible bond contributes \(e^{-\beta}\) and receives the
additional factor \(e^{2\beta}-1\) if open. Summing over the common sign
on each component gives its factor of two
\cite[Definition~2.1 and Proposition~2.9]{gkp}. For a wired exterior the
factor from assigning a sign to its distinguished component is common to
all configurations and cancels. At finite \(\Delta\) and \(0<\beta<\infty\)
all feasible configurations have positive weight.

We use two properties of this joint law. Increasing functions are
positively correlated at every fixed exterior, and increasing the exterior
in the site--bond order stochastically increases the block law
\cite[Propositions~2.15 and~2.16]{gkp}. The latter property refers to an
update of the full block, with all its incident bonds.

\begin{lemma}[From local updates to box comparisons]\label{lem:couple}
Consider either all singleton blocks or all nearest-neighbour pairs in a
finite cube of side at least two. Suppose that at two parameter values the
first block law is dominated by the second for every common exterior.
Then the first finite-volume law is dominated by the second under any
common fixed boundary condition. For wired boundary conditions the same
order holds in the infinite-volume limit.
\end{lemma}
\begin{proof}
For ordered current configurations, first change parameters at the lower
exterior and then increase the exterior at the second parameters.
Both exteriors extend to compatible ordered configurations by occupying
every block site and closing all incident bonds. The
resulting conditional laws are ordered, so on the finite state space they
admit an order-preserving coupling. Choose the same block uniformly in
both copies and resample it with this coupling. Each marginal update is
reversible for its own finite-volume law by the domain Markov property.
Every block can be emptied with positive probability. A sweep through
blocks covering the cube can therefore reach the empty interior from any
configuration, and reversibility gives the return paths. The chains have
self-loops. Starting both empty and passing to equilibrium proves the box
comparison. The wired infinite-volume measures are weak limits of their
box laws \cite[Proposition~3.1]{gkp}, so the ordering passes to cylinder
events and hence to the limiting laws.
\end{proof}

\section{Two comparisons of conditional probabilities}

Fix a compact rectangle \(K\subset (0,\infty)\times\R\) of parameters
\((\beta,\Delta)\). All constants in this section are uniform over the
exterior, the location of the block, and the containing cube. We write
\(P\) for the block law at a fixed exterior. Increasing events are
restricted to the feasible states for that exterior. The empty and sure
events have constant probability throughout \(K\).

\subsection{Increasing the occupation field}

For \(B=\{x\}\), let \(m\le2d\) be the number of occupied neighbours.
Normalize the vacant state, whose incident bonds are all closed, to weight
one. An occupied state joins \(x\) to a subset \(S\) of these neighbours.
If \(S\) meets \(j(S)\) distinct exterior classes, its weight from
\eqref{eq:weights} is
\[
 w(S)=e^\Delta\,2^{1-j(S)}e^{-m\beta}(e^{2\beta}-1)^{|S|}.
\]
Adding the site first creates one component, and the open bonds then merge
it with \(j(S)\) exterior components. The odds of occupation satisfy
\[
 O=\sum_S w(S)\le 2e^{\Delta-m\beta}
 \sum_{S}(e^{2\beta}-1)^{|S|}=2e^{\Delta+m\beta}.
\]
Let \(U\) be any nonempty proper increasing event. The vacant configuration
is the least element, so \(U\) consists entirely of occupied configurations.
Each term in its numerator has the same factor \(e^\Delta\). Differentiating
its probability, with normalizing denominator \(1+O\), gives
\begin{equation}\label{eq:vac}
 \partial_\Delta\log P(U)=\frac{1}{1+O}=P(\psi_x=0).
\end{equation}
The logarithmic \(\beta\)-derivative of an occupied weight is
\(-m+2|S|/p\). For the vacant state it is zero. All these values lie in
an interval of length \(2m/p\). Since \(\partial_\beta\log P(U)\) is
the conditional mean of this derivative on \(U\) minus its unconditional
mean, its absolute value is at most \(4d/p\).
Consequently, with
\begin{equation}\label{eq:c}
 c=\min_{(\beta,\Delta)\in K}
 \frac{1-e^{-2\beta}}{4d(1+2e^{\Delta+2d\beta})}>0,
\end{equation}
every increasing event has nondecreasing probability along any segment
\((\beta-ct,\Delta+t)\) in \(K\). Lemma~\ref{lem:couple} gives the same
comparison for the wired infinite-volume law.

\subsection{Increasing the inverse temperature}

Take adjacent sites \(B=\{x,y\}\) and write \(b=(\psi_x,\psi_y)\).
For the four occupation patterns put
\[
 q_b=P\big((\psi_x,\psi_y)=b\big),\qquad h(b)=P(U\mid b).
\]
We again take \(U\) nonempty, proper and increasing, so \(h(00)=0\).
Given \(b\), the bonds have the ordinary \(q=2\) random-cluster law on the
eligible graph. Adding eligible edges or increasing \(\beta\) increases
this bond law. For example, conditional on the other bonds, an eligible
edge opens with probability \(p\) if its endpoints are already connected
and \(p/(2-p)\) otherwise. A common edge update gives both comparisons,
with omitted edges fixed closed. It follows that \(h\) increases in
\(b\) and \(\partial_\beta h(b)\ge0\).

Let \(E(b)\) denote the eligible edges with their multiplicities. Give
independent fair signs \(\sigma\) to \(x,y\) and to the contracted exterior
vertices. An unused sign at a vacant site integrates to one. The occupation
weights before normalization may be taken to be
\[
 W(b)=(2e^\Delta)^{b_x+b_y}\,
   \E\exp\!\left(\beta\sum_{uv\in E(b)}\sigma_u\sigma_v\right).
\]
To see this, expand each edge factor as
\(e^{-\beta}(1+(e^{2\beta}-1)\ind_{\sigma_u=\sigma_v})\).
Summation over the signs recovers~\eqref{eq:weights}, up to the fixed
number of sign assignments to the exterior vertices. Thus
\(g(b)=\partial_\beta\log W(b)\) is a sum of Ising edge correlations
over \(E(b)\). Each correlation is the corresponding FK connection
probability, so it is nonnegative and increases when edges are added.

Going from \(10\) or \(01\) to \(11\) adds the edge \(xy\). Even with
every other edge deleted its correlation is \(\tanh\beta\). Hence
\(g(b)-\tanh(\beta)\ind_{\{b=11\}}\) is increasing on the four
patterns. The occupation marginal is positively associated. Differentiating
\(P(U)=\sum_b q_b h(b)\) and using this association gives
\begin{align}
 \partial_\beta P(U)
 &= \E[\partial_\beta h]+\Cov(h,g)\notag\\
 &\ge \tanh(\beta)\,q_{11}\big(h(11)-P(U)\big)\notag\\
 &\ge \tanh(\beta)\,q_{11}q_{00}\,P(U).\label{eq:pair}
\end{align}
For the last step, \(h(00)=0\) and \(h(b)\le h(11)\) give
\(P(U)\le(1-q_{00})h(11)\).

There are only finitely many exterior types for the pair: a subset of its
neighbours and a partition of that subset. For each type \(q_{00}\) and
\(q_{11}\) are continuous and strictly positive on \(K\). Their product
times \(\tanh\beta\) therefore has a common positive minimum \(b_K\).
The logarithmic field derivative of a configuration weight is the number
of occupied block sites, between zero and two, giving
\(|\partial_\Delta\log P(U)|\le2\). By~\eqref{eq:pair}, every increasing
event has nondecreasing probability along any segment
\((\beta+Ct,\Delta-t)\) in \(K\), where \(C=2/b_K\).
Lemma~\ref{lem:couple} now applies with adjacent-pair updates.

\section{Passage to the critical curve}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Let \(\theta(\beta,\Delta)\) denote the wired probability that the
origin is connected to infinity. In the wired Edwards--Sokal coupling
this equals the plus-state magnetization. In particular, it is positive
for \(\beta>\bc(\Delta)\) and zero for \(\beta<\bc(\Delta)\)
\cite[Corollary~2.13 and Propositions~3.1--3.4]{gkp}.
The comparisons just proved apply to \(\theta\) by first testing an
open connection to the boundary of a finite cube and then increasing its
radius to infinity.

Fix a compact field interval \(I\). By continuity and nontriviality of the
critical curve \cite[Propositions~3.6 and~3.8]{gkp}, its graph over \(I\)
lies in the interior of a compact rectangle \(K\subset(0,\infty)\times\R\).
Use \(c\) and \(C\) from the two comparisons on this rectangle. For
\(\Delta_1<\Delta_2\) in \(I\), put \(t=\Delta_2-\Delta_1\).
For all sufficiently small \(t>0\) and \(\epsilon>0\), compare first from
\((\bc(\Delta_1)+\epsilon,\Delta_1)\) along direction \((-c,1)\).
The starting point percolates and therefore so does the endpoint. This gives
\[
 \bc(\Delta_2)\le\bc(\Delta_1)+\epsilon-ct .
\]
Next start at \((\bc(\Delta_2)+\epsilon,\Delta_2)\) and follow
\((C,-1)\). Its endpoint at field \(\Delta_1\) also percolates, so
\[
 \bc(\Delta_1)\le\bc(\Delta_2)+\epsilon+Ct .
\]
Let \(\epsilon\downarrow0\). The permissible step size can be chosen
uniformly in \(I\), since the graph stays a positive distance from the
edge of \(K\). Subdivision of \([\Delta_1,\Delta_2]\) and summation give
\eqref{eq:slopes} for every pair in \(I\). Both comparisons started strictly
above criticality, so the value of the magnetization at the critical point
plays no role.
\end{proof}

\paragraph*{Acknowledgment.} OpenAI Codex assisted in developing the block
comparisons and preparing the manuscript.

\end{document}